\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\author{Sultan Zhanakhmetov\\[2pt]
\small\href{mailto:sultan.zhanakhmetov@gmail.com}{\texttt{sultan.zhanakhmetov@gmail.com}}\\[-1pt]
\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID: 0009-0001-4191-7689}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\newcommand{\ind}{\mathbf1}

\newcommand{\sech}{\operatorname{sech}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\arctanh}{\operatorname{arctanh}}
\title{Sharp spectral asymptotics for diffusion Gramians on\\perturbed lattices}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study positive Cauchy matrices with quadratic rates on uniformly separated bounded perturbations of the positive integers.
For unit asymptotic spacing and a fixed normalization we obtain
$\lambda_k\sim C_* k^{-1/2}\exp(-\pi\sqrt{k})$ with
$C_*=\sqrt2\,e\,\mathrm B(3/4,1/2)/\pi$.
The proof combines a constrained energy estimate for principal minors with a sampling estimate in a strip and a continuous evaluation problem.
For boundary diffusion in a mixed rod, a symmetric slab, a circular cylinder and a sphere this gives the same leading constant in the balanced truncation error after removing any conserved mode. We test a geometry-dependent correction to the order numerically.
\end{abstract}


\section{Statement and context}
Let $0<y_0<y_1<\cdots$ satisfy
\begin{equation}\label{grid}
\sup_{j\ge0}|y_j-j|<\infty,\qquad \inf_{j\ge0}(y_{j+1}-y_j)>0.
\end{equation}
Put
\[
 P_{ij}=\frac{2}{\pi^2(y_i^2+y_j^2)},\qquad
 N(t)=\#\{k:\lambda_k(P)>e^{-t}\},\qquad G=\mathrm B(3/4,1/2)/\pi .
\]
This is the Gram matrix of $\sqrt2\exp(-\pi^2 y_j^2 s)$ on the positive half-line. It is positive and trace class by summability of the diagonal. Finite sections have full rank by the Cauchy formula. Positive eigenvalues are numbered from one in decreasing order, with multiplicities.

\begin{theorem}\label{main}
For each grid satisfying \eqref{grid}, as $t\to\infty$,
\[
 \pi^2 N(t)=t^2-2t\log t+2[1+\log(\pi\sqrt2 G)]t+o(t).
\]
Consequently, with $C_*=\sqrt2\,eG$ and $K_*=4C_*/\pi$,
\[
 \lambda_k(P)=C_* k^{-1/2}e^{-\pi\sqrt k}(1+o(1)),\qquad
 2\sum_{k>r}\lambda_k(P)=K_*e^{-\pi\sqrt r}(1+o(1)).
\]
\end{theorem}
Numerically, $C_*=2.9322247\ldots$ and $K_*=3.7334245\ldots$.
In particular $y_j=j+1/2+\nu+O((j+1)^{-1})$ suffices for strictly increasing positive nodes. No interpolation of the nodes is required. Even $y_j=j+1/2+(-1)^j/4$ is allowed. The remainder does not resolve a bounded shift of $r$.

\paragraph{Earlier work.}
The mixed heat equation appears in \cite{Op10,GO}. See also
\cite{Op15,GK} for upper bounds, \cite{Kind} for related generalized Hilbert matrices and \cite{Wid,Lap} for spectral asymptotics in related settings.
For $y_j=j+1/2$ the leading exponent $\pi$ is already obtained by the counting law of \cite[Theorem 3]{HM26} with one-based shift $-1/2$, power two and constant weights $\sqrt2/\pi$. We likewise use Cauchy minors on the logarithmic axis. 
\paragraph{Our contribution.}
Our method resolves the logarithmic correction and the multiplicative constant in the eigenvalue asymptotics. Combining the constrained energy estimate with the sampling bound in Lemma~\ref{sample}, we determine the $t\log t$ and $t$ terms in $N(t)$ with remainder $o(t)$. This sharpens the leading law $-\log\lambda_k\sim\pi\sqrt{k}$ for the mixed rod to a formula with relative error $o(1)$. Theorem~\ref{main} shows that both the factor $k^{-1/2}$ and the constant $C_*$ persist under every perturbation satisfying \eqref{grid}. We are not aware of an earlier asymptotic formula with relative error $o(1)$ for these systems.

For comparison, Stahl \cite{Stahl} determines the prefactor of a root-exponential error in best uniform rational approximation of $x^\alpha$ on $[0,1]$. A related hyperbolic secant kernel occurs in the Fermi gas representation of ABJM theory by Mari\~no and Putrov \cite[Eq.~(3.3)]{MP}. Earlier work \cite{Z20,Z21} concerns central eigenvalues of finite weighted Cauchy matrices and fluctuations of their determinantal subsets. The proof does not use results of these papers.

\section{The logarithmic gas}
Set $x_j=\log y_j$, $R_t=e^tP(1+e^tP)^{-1}$ and $M(t)=\Tr R_t$. Assign a finite index set $A$ probability $e^{t|A|}\det P_{A,A}/\det(1+e^tP)$. Expansion in principal minors and differentiation in one row weight give $\Pr(j\in A)=(R_t)_{jj}$. Finite-section identities pass to the limit by positivity of the sums and norm convergence of resolvents.
The negative log of the unnormalized weight is
\[
 \sum_{i\in A}(2x_i+\log\pi^2-t)+\sum_{i<j\in A}K(x_i-x_j),
 \qquad K(u)=2\log\coth|u|.
\]
For $t\ge2$ the expected occupancy of any part of $[l,l+1)$ in log coordinates is $O(1+t)$, even conditional on the exterior. Indeed the sum of individual activities is $O(e^{t-l})$ by \eqref{grid} and $l$ is bounded below for nonempty blocks. Comparison with the empty block bounds the conditional probability of $m$ particles by
$(C_1e^{t-l})^m e^{-K(1)m(m-1)/2}/m!$.
Above a large multiple of $1+t$ this has a Gaussian tail. For $l>t$ the expected occupancy is $O(e^{t-l})$ by deleting one particle. Thus $M(t)=O(t^2)$.

\section{Energy bounds}
Use $\widehat v(\xi)=\int e^{-ix\xi}v(x)\,dx$ and inverse factor $1/(2\pi)$. For $|\epsilon|\le1/10$,
\[
 K(u)=4\sum_{j\ge0}\frac{e^{-(4j+2)|u|}}{2j+1},\qquad
 \widehat{K(\cdot)\cosh(\epsilon\cdot)}(\xi)\asymp (1+|\xi|)^{-1}.
\]
The transform of $e^{-a|u|}$ is $2a/(a^2+\xi^2)$. Averaging the terms with $a\pm\epsilon$ gives a sum comparable to $\sum_{m\ge1}(m^2+\xi^2)^{-1}$. In particular the energy is equivalent to the squared $H^{-1/2}$ norm. For $w(x)=e^{-\epsilon x}$ symmetrization gives
\begin{equation}\label{coerc}
\int w^2v(K*v)=\langle wv,(K\cosh(\epsilon\cdot))*(wv)\rangle
\ge c\|wv\|_{H^{-1/2}}^2
\end{equation}
for the real densities used below, supported on left half-lines with $O(e^x)$ decay at the left end.

\section{The first part of the grid}
Write $J=\lceil t^{10}\rceil$, $X=\log J$, $J_{\rm out}=\lceil t^{500}\rceil$, $Y=\log J_{\rm out}$,
$b=\pi/2$, $C=\log(2/\pi)$ and $L=t+C$. Condition on the selected indices $A_{\rm out}$ with $j\ge J_{\rm out}$. In the continuous comparison only, use the reference positions of these exterior nodes:
\[
 V(x)=\sum_{j\in A_{\rm out}}K(x-\log(j+1/2)).
\]
This keeps the first possible exterior charge strictly to the right of $Y$ even when $y_{J_{\rm out}}<J_{\rm out}$. On $x<Y$ minimize
\[
 \mathcal J(f)=\tfrac12\langle f,K*f\rangle+\int_{-\infty}^Y(x-L+V(x))f(x)\,dx,
 \quad 0\le f\le e^x,
\]
extending by zero. The feasible set is weakly compact in $L^2$, the quadratic form strictly positive and weakly lower semicontinuous. The left tail of the linear term is uniformly negligible for each fixed exterior configuration. Thus a unique minimizer $f_*$ exists. Its mass is $O(t(1+Y))$: on $\{f_*>0\}$ the first variation gives $K*f_*+x-L+V\le0$ almost everywhere. Each unit block to the right of zero with positive mass therefore has mass at most $L/K(1)$, and the negative axis contributes at most one.

Given $f$, select each $i<J_{\rm out}$ independently with probability
$p_i=\int_i^{i+1}f(\log s)\,ds/s$. Write $m=\sum p_i$, and let $E$ denote the discrete energy with exterior-only terms removed. Uniformly in the exterior,
\begin{equation}\label{round}
 |\E_p E-\mathcal J(f)|\le C_2[1+(1+Y)m].
\end{equation}
Indeed the $t$ terms agree exactly. The remaining one-body discrepancy is $O((1+Y)m+1)$ since the density in $s$ is at most one and $\int_0^1|\log s|ds=1$.
The interaction in these variables is
$2\log[(s^2+v^2)/((s+v)|s-v|)]$.
Fix $D>10(1+\sup|y_i-i|)$. For indices within $D$, the continuous kernel is bounded above by $O(1+Y)+2\log^+(1/|s-v|)$, integrable in the second variable with the density bound, also for an exterior point mass at a reference midpoint across the cut. Distinct actual nodes here cost $O(1+Y)$ by separation. This accounts for the missing diagonal as well. At distance $d>D$ up to index $2J_{\rm out}$ both partial derivatives along the displacement from the actual pair to the comparison pair are $O(1/d)$ by the displayed kernel. Summing gives $O((1+Y)m)$. For exterior $j>2J_{\rm out}$ the two derivatives are $O(J_{\rm out}/j^2)$ and $O(J_{\rm out}^2/j^3)$, respectively. Both tails sum uniformly. This proves \eqref{round}.

Put $f_A(x)=e^x\ind_{\{\lfloor e^x\rfloor\in A\}}$ below $Y$ and zero above. Estimate \eqref{round} applies to this filled-cell density with probabilities zero or one. The conditional Gibbs law minimizes expected energy minus entropy by nonnegativity of relative entropy. Its entropy is at most
$J_{\rm out}\log(1+1/J_{\rm out})+(\log J_{\rm out})\E(|A\cap[0,J_{\rm out})|\mid A_{\rm out})$
by comparison with weights $J_{\rm out}^{-m}$. The conditional mean here is $O(t(1+Y))$ by Section 2. Comparing with the independent law of $f_*$ gives
$\E[\mathcal J(f_A)-\mathcal J(f_*)]=O(t(1+Y)^2)$.
The first variation towards $f_A$ is nonnegative, hence
\begin{equation}\label{energy}
 \E\|f_A-f_*\|_{H^{-1/2}}^2=O(t(1+Y)^2).
\end{equation}

\section{Screening the distant boundary}
Put $I=\pi^2/2$, $\mu=\tfrac12\log2$. On the positive half-line define
\[
 g(u)=\frac{4e^{-2u}}{\pi\sqrt{1-e^{-4u}}},\qquad h(u)=(1-e^{-4u})^{-1/2},
\]
and extend both by zero on the left. Subscripts $+$ and $-$ denote integration against the kernel at $u$ with function argument $x-u$ and $x+u$, respectively. Their Laplace transforms are $\mathrm B(1/2+p/4,1/2)/\pi$ and $\mathrm B(p/4,1/2)/4$. The product is $1/p$, so $g*h=\ind_{(0,\infty)}$. Evaluation and differentiation give $\int g=1$, $\int ug=\mu$, $\int e^{-u}g=G$. For $h_0=h-\ind_{(0,\infty)}$, expansion at zero gives $\int h_0=\mu$ and $h_0(u)=O(e^{-4u})$ at infinity. Substitution $v=e^{-4u}$ gives, for $x>0$,
\[
 \int_0^\infty g(u)g(u+x)\,du=(8/\pi^2)\arctanh(e^{-2x}),\qquad K*=I g_-g_+.
\]
Choose $a,D_0$ by $IGe^a=L+\mu-a=D_0$. Define on the full line
\[
 F(x)=\min(Ge^x,(L+\mu-x)/I),\qquad
 f_\ell=h_+ F'= F+(h_0)_+ F'.
\]
Then $g_+f_\ell=F$ by convolution. For $x\le a$ we have $f_\ell=e^x$ by the transform product at one. Everywhere $f_\ell\le e^x$ since $F'\le Ge^x$. For $a<x<Y$, $F'\ge-1/I$ gives $f_\ell\ge(L-x)/I>0$ for large $t$. Averaging $IF(x+u)$ against $g$ shows $K*f_\ell\le L-x$ with equality on $x\ge a$. The continuation beyond $Y$ may change sign and is $O(t+|x|+1)$ there. All convolutions above converge absolutely at each point by the exponential left tail and the integrable singularities.

Set $v=f_*-f_\ell$ below $Y$ and zero elsewhere. The two first-variation signs on $x<Y$, multiplied by $w^2v$ with $\epsilon=1/100$, yield
\[
 \int w^2v(K*v)\le\int_{x<Y}w^2|v|
 \left(V+|K*(f_\ell\ind_{[Y,\infty)})|\right).
\]
The parenthesis is $O(e^{-2(Y-x)}[t+(1+Y)|A_{\rm out}|])$ by the logarithmic singularity, the gap $\log(1+1/(2J_{\rm out}))$ and exponential decay away from zero. On $[0,Y]$ the mass of $|v|$ is $O(t(1+Y))$ by the preceding bounds and $e^a=O(t)$. On the left $|v|\le 2e^x$. Thus \eqref{coerc} and $\E|A_{\rm out}|=O(t^2)$ give
\[
 \E\|wv\|_{H^{-1/2}}^2=O(t^3(1+Y)^2e^{-2\epsilon Y}).
\]

Smooth $\ind_{[-\log t,X]}$ by convolution with $t^{12}\psi(t^{12}x)$ for a fixed smooth probability density supported in $(-1,1)$. In computing the mass to $X$ the error for each density is $O(t^{-1}+e^Xt^{-12})$. The smoothed function has $H^{1/2}$ norm $O(\sqrt{\log t})$: bound its transform by the minimum of the interval length and $2/|\xi|$, with rapid decay past $t^{12}$. Multiplication by $w^{-1}$ increases this bound by at most $O(e^{\epsilon X})$ by capping the multiplier at $X+1$ and interpolating the $L^2$ and $H^1$ bounds. Duality and \eqref{energy} give
\[
 \sum_{j<J}(R_t)_{jj}=\int_{-\infty}^X f_\ell(x)\,dx+o(t),
\]
since the errors are $O(\sqrt t\log^{3/2}t)$ and
$O(e^{\epsilon(X-Y)}t^{3/2}(1+Y)\sqrt{\log t})$.
The cut here is by index because the cells in $f_A$ are fixed.

Integrating $IF$ to $X$ gives $D_0+[D_0^2-(L+\mu-X)^2]/2$.
The other term integrates to $\int_0^\infty h_0(u)IF(X-u)du=\mu(L+\mu-X)+O(1)$ by the finite first moment and $X-a\sim9\log t$. Hence
\begin{equation}\label{head}
 \sum_{j<J}(R_t)_{jj}=\frac{D_0^2+2D_0-(L-X)^2}{\pi^2}+o(t).
\end{equation}

\section{Sampling without an analytic change of grid}
We have $P_{ij}=e^{-x_i-x_j}k(x_i-x_j)$ where
\[
 k(x)=\pi^{-2}\sech x,\qquad r(\xi)=\widehat k(\xi)=1/(\pi\cosh(b\xi)).
\]
Let $\HH$ have norm $\int|\widehat f|^2/r\,d\xi/(2\pi)=\|f\|_{\HH}^2$. Its reproducing kernel is $k$. By Plancherel the squared norm equals $\pi/2$ times the sum of the squared boundary $L^2$ norms on $\Im x=\pm\pi/4$. Indeed the horizontal Fourier transforms are $e^{-y\xi}\widehat f(\xi)$ at height $y$ by the Cauchy--Riemann equations, first locally in frequency and then by the norm bounds. This also proves the converse for holomorphic functions with uniformly bounded horizontal norms. Bounded analytic multipliers of modulus at most one therefore act contractively.

Write
\[
 B_d(f)=\sum_j y_j^{-2}|f(x_j)|^2,\qquad B_c(f)=\int e^{-x}|f(x)|^2dx.
\]
The map $Tf=(y_j^{-1}f(x_j))_j$ satisfies $TT^*=P$. By the norm of point evaluation in the two metrics,
\[
 (R_t)_{jj}=e^{t-2x_j}\sup_{f\ne0}
 \frac{|f(x_j)|^2}{\|f\|_{\HH}^2+e^tB_d(f)},\qquad
 q(t-x)=e^{t-x}\sup_{f\ne0}
 \frac{|f(x)|^2}{\|f\|_{\HH}^2+e^tB_c(f)}.
\]
The second supremum uses only finite $B_c$. Translation gives dependence on $t-x$ alone. The function $q$ is nondecreasing and $q(T)\le k(0)e^T$.

\begin{lemma}\label{sample}
For $m_t(x)=\exp(-t^5e^{-x})$ and large $t$,
\[
 |B_d(m_tf)-B_c(m_tf)|
 \le C_3 t^{-2}B_c(m_tf)+C_3 e^{-2t}\|f\|_{\HH}^2 .
\]
\end{lemma}
\begin{proof}
Set $h(z)=e^{-z/2}m_t(z)f(z)$. The multiplier is uniformly bounded on $|\Im z|\le\pi/4$ since its modulus is at most
$e^{-\Re z/2}\exp(-t^5e^{-\Re z}/\sqrt2)$. Hence $\|h\|_{\HH}\le C_4\|f\|_{\HH}$. Splitting the Fourier integral at $|\xi|=10t$ yields
\[
 \|h'\|_2\le 10t\|h\|_2+O(e^{-3t})\|f\|_{\HH},
\]
since $\sup_{|\xi|>10t}\xi^2 r(\xi)=O(e^{-6t})$.
Put $p(s)=s^{-1}|h(\log s)|^2$ and $M_0=\lceil t^3\rceil$.
Both $\sum_{j<M_0}p(y_j)$ and $\int_0^{M_0}p(s)ds$ are $O(e^{-ct^2})\|f\|_{\HH}^2$ by the uniform evaluation bound and the mask. For $j\ge M_0$ compare $p(y_j)$ with the integral on $[j,j+1]$. The intervals joining each cell to its sample have bounded overlap by \eqref{grid} and lie above $M_0/2$. The total absolute error is at most
\[
 C_5\int_{M_0/2}^\infty |p'(s)|ds
 \le \frac{2C_5}{M_0}(\|h\|_2^2+2\|h\|_2\|h'\|_2).
\]
Now $\|h\|_2^2=B_c(m_tf)$, proving the claim.
\end{proof}

Test each supremum with the masked functions from the other. The mask contracts $\HH$ and decreases both forms. In the reverse comparison absorb the relative term in Lemma~\ref{sample} into the left side before multiplying by $e^t$. Thus the denominator increases by at most a factor $1+O(t^{-2})$. For $j\ge J$, $m_t(x_j)=1+O(t^{-5})$, so uniformly
\begin{equation}\label{tail}
 (R_t)_{jj}=(1+O(t^{-2}))y_j^{-1}q(t-x_j).
\end{equation}

\section{The continuous evaluation problem}
We prove
\begin{equation}\label{qasy}
 q(T)=(T+C)/(\pi b)+o(1)\qquad(T\to\infty).
\end{equation}
\subsection{A strip factor}
Take $U=e^W$ in $0<\Im z<1/2$ with $\Re W$ the harmonic extension of zero below and $\ell(\xi)=\tfrac12\log r(\xi)$ above. Specifically convolve $\ell$ with
\[
 \mathcal P_y(v)=\frac{\sin(2\pi y)}{\cosh(2\pi v)+\cos(2\pi y)},\qquad 0<y<1/2.
\]
This harmonic kernel has mass $2y$ and tends to the identity kernel at the upper edge. A harmonic conjugate exists since the strip is simply connected. Thus
$|U(\xi)|=1$, $|U(\xi+i/2)|^2=r(\xi)$ and $|U|\le1$.
The first absolute moment of the kernel is uniformly bounded, so $|\Re W|\le C_6(1+|\Re z|)$. Local real analyticity of the data allows reflection after subtracting a local analytic extension with the given real part. Reflect below by $W(z)=-\overline{W(\bar z)}$.

Uniformly on $|\Im z|\le1/4$ as $\Re z\to\pm\infty$,
\begin{equation}\label{Wexp}
 W(z)=-iCz\ \pm ibz^2/2+ic_\pm+O(e^{-\gamma|\Re z|})
\end{equation}
for real $c_\pm$ and some $\gamma>0$. Indeed $\ell(\xi)=(C-b|\xi|)/2+O(e^{-2b|\xi|})$ at infinity. The extension of each affine asymptote is $y(C\mp b\xi)$ by evenness. Subtracting it gives exponentially small real part up to height $3/8$ at the corresponding end by exponential decay of the kernel away from zero. After reflection, interior gradient estimates give exponential decay of the derivative of the analytic difference up to height $1/4$. Integration along horizontal and vertical segments proves \eqref{Wexp}.

\subsection{Isometry}
Put $F(x)=e^{-x/2}f(x)$ and $\widehat F=U\widehat g$ on the real axis. This gives a bijection between $f\in\HH$ with finite $B_c$ and $g\in L^2((1+e^x)dx)$ with
\[
 B_c(f)=\|g\|_2^2,\qquad \|f\|_{\HH}^2=\int e^x|g(x)|^2dx.
\]
Indeed if $v,e^{x/2}v\in L^2$, the horizontal transforms of $e^{yx}v$ form a holomorphic extension of $\widehat v$ with bounded horizontal $L^2$ norms and the indicated upper trace. Conversely the inverse Fourier transform on height $y$ equals $e^{yx}$ times the bottom inverse transform, by the Cauchy--Riemann equations locally in physical space and passage to the edges by the bounded norms. From $g$ to $F$ multiplication by $U$ is bounded, and the upper modulus absorbs the factor $1/r$. Conversely multiply $\widehat F/U$ first by $e^{-\delta z^2}$ for $0<\delta<1$. Its horizontal norms are bounded for each $\delta$ by the growth estimate on $1/U$ and uniformly in $\delta$ on both edges by the moduli there. Logarithmic convexity by the preceding representation and H\"older, followed by Fatou, gives the required bound for the quotient.

Let $u$ be the distributional inverse transform of $U$ on the real axis. For $0<y<1/4$, $e^{yx}u\in L^2$ with transform $U(\xi+iy)$ by \eqref{Wexp} and a contour shift against Fourier transforms of compactly supported smooth tests. In particular $u$ is locally square integrable. For smooth compactly supported $g$ we have $F=u*g$. Evaluation extends by Cauchy--Schwarz to the norm with weight $1+e^{x-t}$ since $(1+e^{-T-v})^{-1}\le C_T e^{2yv}$ on both tails. Density and the isometry thus give
\[
 q(T)=\int_{\R}\frac{|u(v)|^2}{1+e^{-T-v}}\,dv .
\]

\subsection{Inversion}
For real $0<s<1/2$, Tonelli, Euler's integral and Plancherel at height $s/2$ give
\[
 \int e^{-sT}q(T)dT=\frac{\pi}{\sin\pi s}\mathcal A(s),\qquad
 \mathcal A(s)=\frac1{2\pi}\int_{\R}
 \exp\{W(\xi+is/2)-W(\xi-is/2)\}\,d\xi .
\]
Reflection gives the difference in the exponent. Both sides extend holomorphically to $0<\Re s<1/2$ by local domination. Denote the exponential by $B_s(\xi)$. For $0\le\Re s\le1/4$ its modulus is at most one by reflection. For $|\xi|\ge2+|\Im s|$ both arguments are at the same end and \eqref{Wexp} gives
$B_s(\xi)=e^{s(C-b|\xi|)}(1+O(e^{-\gamma|\xi|/2}))$.
Hence
\[
 \mathcal A(s)=\frac{e^{sC}}{\pi b s}+\mathcal B(s),\qquad
 \mathcal B(s)=\frac1{2\pi}\int_{\R}(B_s(\xi)-e^{s(C-b|\xi|)})d\xi .
\]
The difference integral extends continuously to the imaginary axis, with bound $O(1+|\Im s|)$. Near zero it is holomorphic even for small negative real parts by the same tail estimate with $b|\Re s|<\gamma/2$, and $\mathcal B(0)=0$. Thus the principal part of the transform is $(s^{-2}+Cs^{-1})/(\pi b)$.

Subtract a smooth function of $T$ equal to zero below zero and $(T+C)/(\pi b)$ above one. Its transform has the same principal part and decays as $O(|s|^{-2})$ for $|\Im s|\ge1$ uniformly up to the imaginary axis by two integrations by parts. The difference of transforms has an integrable common majorant on $0<\Re s\le1/4$ by the bound on $\mathcal B$ and the sine factor. Fourier inversion on these verticals, then dominated convergence to the imaginary axis at fixed $T$ and the Riemann--Lebesgue lemma give \eqref{qasy}. Continuity follows from the kernel norm integral.

\section{Counting without smoothing}
The function $v^{-1}q(t-\log v)$ is positive and decreasing. Since $y_j=j+O(1)$, comparison with sums shifted by fixed integers costs $O(t/J)$ at the cut. By \eqref{tail}, \eqref{qasy} and the exponential bound at negative arguments,
\[
 \sum_{j\ge J}(R_t)_{jj}
 =\int_{-\infty}^{t-X}q(T)dT+O(t/J+1)
 =\frac{(L-X)^2}{\pi^2}+o(t).
\]
Adding \eqref{head} gives $\pi^2M(t)=D_0^2+2D_0+o(t)$, where
$D_0+\log D_0=L+\mu+\log(IG)$. Thus
$D_0=t-\log t+\log(\pi\sqrt2 G)+o(1)$ and the claimed counting expansion holds for $M$.

Put $a_k=-\log\lambda_k$, $p(x)=(1+e^{-x})^{-1}$, $l=p'$. Then $M(t)=\sum p(t-a_k)$ and $[M(t+h)-M(t)]/t\to2h/\pi^2$ for fixed $h>0$. The difference $M(v+2)-M(v-1)$ counts each $a_k\in[v,v+1]$ with weight at least $p(1)-p(-1)>0$. Thus each unit interval $[v,v+1]$ contains the negative logarithms of $O(1+|v|)$ eigenvalues, using also the lower bound on $a_k$.

The measures $\eta_t=t^{-1}\sum\delta_{a_k-t}$ for $t\ge1$ have mass $O(1+|m|)$ on $[m,m+1]$. Every subsequential vague limit $\eta$ satisfies
\[
 \int[p(x+h-y)-p(x-y)]d\eta(y)=2h/\pi^2
\]
by exponential tails. Divide by $h$ and pass to zero to get $l*\eta=2/\pi^2$. The beta integral gives $\widehat l(\xi)=\pi\xi/\sinh(\pi\xi)$, with value one at zero. Fourier transformation of tempered distributions and division locally on compactly supported tests show $\eta=(2/\pi^2)dy$. Local boundedness gives vague precompactness, so the full family converges. Consequently
\[
 [N(t)-M(t)]/t=\int[\ind_{\{y<0\}}-p(-y)]d\eta_t(y)\to0
\]
by uniform tails, absence of a limiting atom at zero and oddness almost everywhere.

At $t_k=\pi\sqrt k+\tfrac12\log k-\log C_*$ the counting polynomial with its logarithmic term equals $k+o(\sqrt k)$ after division by $\pi^2$. Replacing $t_k$ by $t_k\pm\delta$ changes this by $\pm(2/\pi)\delta\sqrt k+o(\sqrt k)$ for fixed $\delta>0$. Monotonicity implies $a_k=t_k+o(1)$. Integral comparison of the decreasing eigenvalue equivalent gives the tail and completes Theorem~\ref{main}.

\section{Four boundary diffusion problems}
Measure length in units of the radius or rod length, time in units of length squared divided by diffusivity, and take zero initial deviation. On $0<\rho<1$ use the radial equation
\[
 c_\tau=\rho^{1-d}(\rho^{d-1}c_\rho)_\rho,\qquad c_\rho(1)=u,
\]
with regularity at zero and symmetry for $d=1,2,3$ (half-slab, circular cylinder, sphere). The mean $\bar c=d\int_0^1 c\rho^{d-1}d\rho$ satisfies $\bar c'=du$. Preserve this integrator exactly and use output $c(1)-\bar c$ for the stable system. For the mixed rod take $d=1$, $c(0)=0$ instead of symmetry, and output $c(1)$ without a conserved mode.

\begin{corollary}
For all four stable systems the Hankel singular values obey Theorem~\ref{main}. The error of order-$r$ balanced truncation, defined by the limit of modal sections, is
\[
 E_r=\|H-H_r\|_\infty=2\sum_{k>r}\lambda_k(P)
      \sim K_*e^{-\pi\sqrt r}.
\]
\end{corollary}
\begin{proof}
The normalized mixed rod eigenfunctions are $\sqrt2\sin(\pi(j+1/2)\rho)$. For the radial problems write $\alpha=d/2-1$. Regular positive modes are proportional to $\rho^{-\alpha}J_\alpha(z\rho)$, with $J_{\alpha+1}(z)=0$ by differentiation. These are the radial Neumann eigenfunctions with the constant removed. Their squared norm before normalization in weight $\rho^{d-1}$ is
\[
 \int_0^1\rho J_\alpha(z\rho)^2d\rho
 =\tfrac12[J_\alpha(z)^2-J_{\alpha-1}(z)J_{\alpha+1}(z)]
 =\tfrac12J_\alpha(z)^2
\]
by the Bessel equation and recurrences. Hence the normalized endpoint values can all be chosen $\sqrt2$. Integration by parts gives the same input coefficients. The standard positive Bessel zero expansion \cite[Eq.~10.21.19]{DLMF} gives the following table with $j$ starting at zero and $z_j=\pi y_j$.
\[
\begin{array}{lcc}
\toprule
 &z_j& \nu\ \text{in }y_j=j+1/2+\nu+O((j+1)^{-1})\\
\midrule
\text{Mixed rod}&\pi(j+1/2)&0\\
\text{Slab}&\pi(j+1)&1/2\\
\text{Cylinder}&(j+1)\text{st positive zero of }J_1&3/4\\
\text{Sphere}&(j+1)\text{st positive root of }\tan z=z&1\\
\bottomrule
\end{array}
\]
Thus the stable transfer is $H(p)=\sum_{j\ge0}2/(p+z_j^2)$ and both Gramians equal $P$. The Hankel operator is the product of the observability map and its adjoint, with nonzero spectrum that of $P$.

For finite sections diagonalize the common Gramian orthogonally. In these coordinates the symmetric negative definite generator $A$ and the input vector $b_0$ satisfy $A\Lambda+\Lambda A=-b_0 b_0^\top$. Multiplication by $-A^{-1}$ and taking traces gives $H(0)=2\Tr\Lambda$, with the same identity for the retained block. In this single-input single-output symmetric setting the lower bound of Opmeer and Reis \cite{OR} equals twice the discarded sum. The trace argument above shows directly that the error at zero attains the standard balanced truncation upper bound \cite{GO}.

For clarity, the finite-section reductions converge for fixed $r$. Finite sections converge in trace norm by the Hilbert--Schmidt Gram factorization. A normalized eigenvector $v$ of eigenvalue bounded away from zero satisfies $v_j=O((1+j)^{-3/2})$ by the row $\ell^2$ norm, hence $v_j=O((1+j)^{-2})$ by summability and the entry bound. These estimates hold uniformly for sections extended by zeros. For a real eigenvector of eigenvalue $\lambda>0$,
\[
 \left|\sqrt2\sum v_j\right|^2=2\lambda\sum z_j^2 v_j^2
\]
by summing $(z_i^2+z_j^2)P_{ij}=2$ against $v_iv_j$, with absolute convergence. The input functional is injective on each eigenspace, so all positive eigenvalues are simple. The leading eigenvectors converge up to signs by norm perturbation, and their inputs converge by the uniform tail bound. The reduced entries $-(b_0)_i(b_0)_j/(\lambda_i+\lambda_j)$ converge to a strictly negative definite matrix by the Cauchy formula. This implies uniform convergence of the reduced transfers on the imaginary axis by the resolvent identity. The full transfers converge uniformly there by $\sum 2/z_j^2<\infty$. Taking limits proves the claim.
\end{proof}

\section{Order estimates and a numerical shift}
Let $\varepsilon$ be an absolute tolerance for the stable transfer. The tail equivalent gives a first estimate
\[
 r_0=\left\lceil\pi^{-2}\log^2(K_*/\varepsilon)\right\rceil.
\]
For small tolerances it locates the least admissible balanced order within $o(\log(1/\varepsilon))$ by bracketing between two consecutive tails. It gives no guarantee after rounding. The empirical alternative is
$r_\nu=\lceil\pi^{-2}\log^2(K_*/\varepsilon)-\nu\rceil$.

\paragraph{Two distinct tests.}
A numerical conjecture for these four problems is
$\log(E_r^{(\nu)}/E_r^{(0)})=-\pi\nu/(2\sqrt r)+o(r^{-1/2})$.
This concerns a ratio. It does not imply $E_r^{(0)}=K_*e^{-\pi\sqrt r}(1+o(r^{-1/2}))$.
Separate the diagnostics
\[
 d_r=-\frac{2\sqrt r}{\pi}\log\frac{E_r^{(\nu)}}{E_r^{(0)}},\qquad
 h_r=\pi^{-2}\log^2(K_*/E_r^{(\nu)})-r .
\]
The last three columns count outcomes for $r_\nu$ on 1001 tolerances
$10^{-2-i/100}$, $0\le i\le1000$, relative to the least $r$ with $E_r\le\varepsilon$.
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
 & $\nu$ & $d_{160}$ & $h_{160}$ & Low & Exact & High\\
\midrule
Rod & 0 & 0 & $-0.01128$ & 3 & 994 & 4\\
Slab & 0.50 & 0.49962 & 0.48871 & 6 & 991 & 4\\
Cylinder & 0.75 & 0.74310 & 0.73265 & 16 & 985 & 0\\
Sphere & 1 & 0.98240 & 0.97259 & 41 & 960 & 0\\
\bottomrule
\end{tabular}
\end{center}
Each nonzero discrepancy has magnitude one in this test. For the sphere $r_0$ is exact 41 times and high 960 times. For instance at $\varepsilon=0.0074131024$ the shifted estimate gives three but $E_3=0.00742169\ldots$ requires four. Neither rule is a certified upper bound.

\paragraph{Spherical particle.}
Solid-phase diffusion in simplified lithium-ion battery models is a standard application of spherical reduction \cite{Mayhew}. Solving the transformed radial equation gives
\[
 H(p)=\frac1{\sqrt p\coth\sqrt p-1}-\frac3p,\qquad H(0)=1/5.
\]
Errors below are percentages of the stable DC gain. We use $100K_*\exp(-\pi\sqrt{r+1})/H(0)$ for the predicted error. The Pad\'e column uses the maximum on a logarithmic mesh of 120001 dimensionless angular frequencies from $10^{-2}$ to $10^{10}$ for the $[r-1/r]$ approximant obtained by retaining $2r$ denominators of $1/(5+p/(7+p/(9+\cdots)))$. For direct modal truncation the maximum is the discarded DC gain by positivity.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$r$ & Balanced & Prediction & Pad\'e & Modal\\
\midrule
3 & 3.711 & 3.486 & 6.473 & 25.306\\
5 & 0.887 & 0.849 & 2.954 & 16.880\\
8 & 0.155 & 0.151 & 1.340 & 11.256\\
\bottomrule
\end{tabular}
\end{center}
Five stable states and one integrator suffice for the one-percent criterion in this example. The balanced method is established. Our prediction concerns its order. Low-frequency comparisons may favor Pad\'e. The calculation does not measure cell voltage error or controller performance.

\paragraph{Reproducibility.}
The accompanying script uses discrete Gaussian quadrature on dyadic index blocks below $2^{90}$, keeping the first small blocks exactly. For fractional indices in the cylinder case the Bessel phase is interpolated by solving
$J_1(z)\cos(\pi j)+Y_1(z)\sin(\pi j)=0$ near the McMahon estimate, using the expansion alone for large arguments. The positive sign follows from the asymptotic phases of $J_1,Y_1$. A pivoted Cauchy Cholesky factor is evaluated by successive products of $(x-h)/(x+h)$ at rates $x$ and pivots $h$. This update follows by subtracting a single pivot outer product from the Cauchy kernel. Squared singular values give the eigenvalues. Changing quadrature order and column count from $(32,440)$ to $(36,480)$ changed the first 200 eigenvalues by less than $2\cdot10^{-11}$ relatively. Twice the computed traces agree with $1,1/3,1/4,1/5$ to $10^{-14}$ absolutely. These are numerical checks without certified error enclosures.

\paragraph{Use of AI.}
OpenAI ChatGPT and Anthropic Claude were used extensively in developing and checking the mathematical arguments, drafting the manuscript and preparing numerical tests.


\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}
\bibitem{HM26} Anonymous,
\emph{How fast do the singular values of the integrated Hausdorff
moment operator decay? A sharp counting law for weighted Cauchy
matrices and their finite sections},
Zenodo, version 0.1.0-candidate, 2 December 2026,
\href{https://doi.org/10.5281/zenodo.24734348}{doi:10.5281/zenodo.24734348}.
\bibitem{GK} L. Grubi\v{s}i\'c and D. Kressner,
\emph{On the eigenvalue decay of solutions to operator Lyapunov equations},
Systems Control Lett. 73 (2014), 42--47.
\href{https://doi.org/10.1016/j.sysconle.2014.09.006}{DOI}.
\bibitem{GO} C. Guiver and M. R. Opmeer,
\emph{Model reduction by balanced truncation for systems with nuclear
Hankel operators}, SIAM J. Control Optim. 52 (2014), 1366--1401.
\href{https://doi.org/10.1137/110846981}{DOI}.
\bibitem{Kind} S. Kindermann,
\emph{On the type of ill-posedness of generalized Hilbert matrices and
related operators}, Numer. Funct. Anal. Optim. 45 (2024), 484--505.
\href{https://doi.org/10.1080/01630563.2024.2384869}{DOI}.
\bibitem{Lap} A. A. Laptev,
\emph{Spectral asymptotic behavior of a class of integral operators},
Math. Notes 16 (1974), 1038--1043.
\href{https://doi.org/10.1007/BF01149794}{DOI}.
\bibitem{Op10} M. R. Opmeer,
\emph{Decay of Hankel singular values of analytic control systems},
Systems Control Lett. 59 (2010), 635--638.
\href{https://doi.org/10.1016/j.sysconle.2010.07.009}{DOI}.
\bibitem{Op15} M. R. Opmeer,
\emph{Decay of singular values of the Gramians of infinite-dimensional
systems}, European Control Conference (2015), 1183--1188.
\href{https://www.maths.bath.ac.uk/~mo221/articles/2015ECC-singularvalues.pdf}{Author's PDF}.
\bibitem{Wid} H. Widom, \emph{Hankel matrices},
Trans. Amer. Math. Soc. 121 (1966), 1--35.
\href{https://doi.org/10.1090/S0002-9947-1966-0187099-X}{DOI}.
\bibitem{DLMF} NIST Digital Library of Mathematical Functions, 
\href{https://dlmf.nist.gov/10.21}{Section 10.21, Zeros}.
\bibitem{Mayhew} C. Mayhew, W. He, C. Kroener, R. Klein, N. Chaturvedi and A. Kojic,
\emph{Investigation of projection-based model-reduction techniques for solid-phase diffusion in Li-ion batteries}, American Control Conference (2014).
\href{https://doi.org/10.1109/ACC.2014.6859408}{DOI}.
\bibitem{OR} M. R. Opmeer and T. Reis,
\emph{A lower bound for the balanced truncation error for MIMO systems},
IEEE Trans. Automat. Control 60 (2015), 2207--2212.
\bibitem{Stahl} H. Stahl,
\emph{Best uniform rational approximation of $x^\alpha$ on $[0,1]$},
\href{https://arxiv.org/abs/math/9301217}{arXiv:math/9301217}.
\bibitem{MP} M. Mari\~no and P. Putrov,
\emph{ABJM theory as a Fermi gas},
\href{https://arxiv.org/abs/1110.4066}{arXiv:1110.4066}.
\bibitem{Z20} S. Zhanakhmetov, The central eigenvalues of weighted Cauchy matrices with one free interval, \href{https://hexagonmath.org/2612.09815}{Hexagon 2612.09815} (2026).
\bibitem{Z21} S. Zhanakhmetov, Point counts and linear statistics for determinantal subsets of Cauchy matrices, \href{https://hexagonmath.org/2612.09856}{Hexagon 2612.09856} (2026).
\end{thebibliography}
\end{document}